\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{18,72,94}
\hypersetup{pdftitle={A Cubic Balog-Szemeredi-Gowers Theorem and Additive Energy of Progression-Free Sets},pdfauthor={Xidan Song},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,pdfdisplaydoctitle=true}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A Cubic Balog--Szemer\'edi--Gowers Theorem\\[4pt]
and Additive Energy of Progression-Free Sets\par}
\vspace{13pt}
{\large Xidan Song\par}
\vspace{5pt}
{\small School of Computer Science, Wuhan University\par}
{\small\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}\quad$\cdot$\quad
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}\par}
\vspace{6pt}
{\small 29 December 2026\quad$\cdot$\quad\doiurl{10.5281/zenodo.25753836}}
\end{center}

\begin{abstract}
Let $A$ be a finite nonempty subset of an abelian group with additive energy at least $|A|^3/K$. For every $0<\varepsilon<1$ there is a single subset $U\subseteq A$ of size at least $(1-\varepsilon)|A|/\sqrt K$ such that $|U+U|+|U-U|\le 2^{28}\varepsilon^{-4}K^3|U|$. The proof uses a weighted collision estimate and two reciprocal counts. We integrate the sizes of the output sets so that every distinct output is counted over one interval of thresholds. We also give an extraction theorem for an arbitrary finitely supported probability law. Applied to sets in $\mathbb F_q^r$ with no nonconstant three-term arithmetic progression, it yields inequalities between the collision probabilities of sums of different lengths. For odd primes $q$ and sets of size at least $q^{r-O(1)}$, as $q,r\to\infty$, the normalized second and third energies are at most $\exp(-(0.05754908-o(1))r)$ and $\exp(-(0.07864224-o(1))r)$, respectively. We give stronger second-energy estimates under conditions on representation counts. The cubic theorem and the probability-law extraction lemma are formalized in Lean 4.
\end{abstract}

\noindent{\small\emph{2020 Mathematics Subject Classification.} Primary 11B30. Secondary 05A20, 11B25.}

\section{Introduction}

For a finite set $A$ in an abelian group, write
\[
 E_2(A)=|\{(a,b,c,d)\in A^4:a+b=c+d\}|.
\]
If $|A+A|\le K|A|$, then $E_2(A)\ge |A|^3/K$ by Cauchy--Schwarz.
The converse problem asks how many points we can retain while controlling
the size of the sumset or difference set. The following bound controls both
sets at once.

\begin{theorem}\label{thm:simultaneous}
Let $A$ be a nonempty finite subset of an abelian group and let $K\ge1$.
If $E_2(A)\ge |A|^3/K$, then for every $0<\varepsilon<1$
there is a nonempty $U\subseteq A$ such that
\begin{equation}\label{eq:cubic}
 |U|\ge (1-\varepsilon)|A|/\sqrt K,\qquad
 |U+U|+|U-U|\le 2^{28}\varepsilon^{-4}K^3|U|.
\end{equation}
\end{theorem}

\subsection{Comparison with previous results}
The theorem of Balog and Szemer\'edi \cite{BS} and the polynomial
bounds of Gowers \cite[Proposition~12]{Gowers} led to a quantitative
problem with two exponents. Given $E_2(A)\ge |A|^3/K$, one asks for
$|U|\gg K^{-\alpha}|A|$ and $|U-U|\ll K^\beta|U|$.
The following table compares a selection of bounds. For rows containing
$\xi$, this is an arbitrary fixed positive number.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcc@{}}
\hline
Result & $\alpha$ & $\beta$\\ \hline
Schoen \cite{Schoen} & $1$ & $4$\\
Reiher and Schoen \cite[Theorem~1.2]{RS} & $1/2$ & $4$\\
Bloom \cite[Theorem~8]{Bloom} & $100/81+\xi$ & $100/27+\xi$\\
Zhi \cite[Theorem~1.1]{Zhi} & $1/2$ & $157/43$\\
Zhi \cite[Theorem~1.2]{Zhi} & $12/13$ & $46/13$\\
Theorem~\ref{thm:simultaneous} & $1/2$ & $3$\\ \hline
\end{tabular}
\end{center}

At $\alpha=1/2$, the factor $1-\varepsilon$ in the size bound
is the same as in \cite{RS,Zhi}. Reiher and Schoen explain the
obstruction to increasing it to $1+\varepsilon$ and already
obtain a cubic difference bound in the large-difference case
\cite[Lemma~3.1]{RS}. On page 2 of the preprint they ask whether the cubic bound can also
be obtained in the remaining case. Theorem~\ref{thm:simultaneous}
gives the bound for every set, using a division into cases according
to \emph{sum} multiplicities. The optimal growth exponent remains unknown. For the lower bound
$\log 4/\log(27/16)$ from lattice balls, see the discussion in
\cite[p.~2 of the preprint]{RS}.

The cubic power in a graph version of the theorem has a different
meaning. For example, the estimate recalled in \cite[p.~2]{Shao}
uses the third power of the size parameter of a restricted sumset,
as well as a power of the inverse graph density, and bounds a
cross-sum of two subsets. Here $K$ is determined by energy alone.

\subsection{Method and further results}
The collision argument builds on Bloom \cite[Lemma~11]{Bloom}
and Zhi \cite[Lemmas~3.1--3.2]{Zhi}. Zhi uses reciprocal
multiplicities and integrates layers of input weights
\cite[Lemma~4.1]{Zhi}. We test an arbitrary collection of
ordered pairs against the same original weights. In a fixed row
we then use one cost with two denominators, one for sums and one
for differences. Each output has an upper bound on the entire
interval of thresholds at which it occurs. Summing these bounds
over outputs avoids a loss from choosing a common dyadic scale.

A second form of extraction, Lemma~\ref{lem:weightedtest}, tests
$A$ against a probability law $f$. The weights of the rows are
$f(i)$ in the collision argument and $f(i)^2$ when summing the
bounds for the outputs. The resulting estimate applies to general
mixed energies. For comparison, asymmetric structural theorems such
as \cite[Theorem~1.1]{Green} describe an approximate group and its
translates. Our conclusion bounds both expansion ratios on a subset
of the specified first set.

The finite-field application starts from the compression inequality
of \cite[Proposition~13.18]{Song}. That paper asked whether the
large-field decay rate $\kappa_0/4$ could be increased.
Corollary~\ref{cor:bettercapenergy} gives $\kappa_0/3$.
Theorem~\ref{thm:mixedmoment} relates different orders of energy.
We then prove a restricted-sum estimate and give two ways to improve
on the cubic power in particular ranges. One gives an actual subset
under an upper-tail condition. The other uses Cartesian powers and
controls the energy of the original set. The integer extremal problem
in \cite{Song} remains open at the level of its leading constant.

\paragraph{Notation.}
All sumsets and difference sets are ordinary sets. Representations
are ordered. Write $r_{A\pm B}(z)$ for the number of pairs
$(a,b)\in A\times B$ with $a\pm b=z$.
We use counting measure, $\widetilde f(x)=f(-x)$,
$(f*g)(t)=\sum_x f(x)g(t-x)$, and $\mu_A=\ind_A/|A|$.
For integers $j\ge1$ put $E_j(A)=\|\ind_A^{*j}\|_2^2$.
Thus $E_j(A)/|A|^{2j-1}=|A|\|\mu_A^{*j}\|_2^2$.
For $j>2$ this convention differs from the $j$th moment of
$r_{A-A}$ used in \cite{Zhi}. All logarithms are natural.
The symbols $\ll$ and $\gg$ allow absolute constants unless
parameters are specified.

\section{Proof of the cubic theorem}\label{sec:simultaneous}

\begin{proof}[Proof of Theorem~\ref{thm:simultaneous}]
Put $n=|A|$. We may decrease $K$ to $n^3/E_2(A)$.
This increases the required size and decreases the permitted growth.
Write $\delta=\varepsilon/2$ for the proof,
so $0<\delta\le1/2$. Set $\eta=\delta/8$ and put
\[
 V(s)=r_{A+A}(s),\quad W(d)=r_{A-A}(d),\quad
 \sum_s V(s)^2=\sum_d W(d)^2=n^3/K .
\]
The equality follows by rearranging $x+x'=y+y'$ as $x-y=y'-x'$.

\smallskip\noindent\emph{Large sum fibers.}
Suppose the sums $s$ with $V(s)\ge(1-\eta)n/\sqrt K$
contribute at least $\eta n^3/K$ to the energy.
Put $D=\{d:W(d)\ge\delta^2 n/(1024K)\}$. For $F_s=A\cap(s-A)$
we have
\[
 \sum_s\#\{(x,y)\in F_s^2:x-y\notin D\}
 =\sum_{d\notin D} W(d)^2\le \delta^2 n^3/(1024K).
\]
Indeed each pair $x,y\in A$ occurs together in $W(x-y)$
fibers. Some large fiber therefore has at most a fraction
$\delta^2/(1024\eta)=\eta/16\le\eta/10$ of such pairs.
Write $b(x)$ for the number of exceptional partners of $x$ in this fiber.
Retain those $x$ for which $b(x)+b(s-x)\le |F_s|/4$. Reflection
permutes the fiber, so the fraction removed is at most $8\eta/10$.
The resulting set $U=s-U$
has size at least $(1-\eta)|F_s|\ge(1-\delta)n/\sqrt K$.
Each difference in $U-U$ has at least $|F_s|/2$
representations in $D-D$ by using common partners.
Since $|D|\le 1024\delta^{-2}nK$ and $U=s-U$,
\[
 \frac{|U+U|+|U-U|}{|U|}\le \frac{4|D|^2}{|F_s||U|}
 \le 2^{24}\delta^{-4}K^3.
\]
Here $|F_s|,|U|\ge n/(2\sqrt K)$, and replacing $\delta$
by $\varepsilon/2$ gives \eqref{eq:cubic}.

\smallskip\noindent\emph{A weighted collision estimate.}
In the remaining case put
\[
 p(s)=\frac{\sqrt K}n V(s)\ind_{V(s)<(1-\eta)n/\sqrt K},
 \qquad Q=\sum_s p(s)^2\le n .
\]
For $i,x\in A$ put $p_{ix}=p(i+x)$.
These weights are at most one, and
\[
 M:=\sum_{i,x\in A} p_{ix}
 =\sum_s V(s)p(s)\ge (1-\eta)n^2/\sqrt K .
\]
Put $D_0=n/\sqrt K$, $d_x=\sum_{i\in A}p_{ix}$ and
$H=\{x\in A:d_x\ge D_0/4\}$, with $h=|H|$.
Since $p_{ix}=p_{xi}$ the total weight outside $H^2$
is at most $(n-h)D_0/2$.
For any collection $G\subseteq H^2$ put
$g_{ix}=p_{ix}\ind_{(i,x)\in G}$, $m=\sum_{i,x}g_{ix}$
and $f(i,j)=\sum_{x\in A}g_{ix}\ind_A(j-x)$.
Then
\[
 \sum_{i\in A,\ j}p(j)f(i,j)
 =\sum_{i,x\in A}g_{ix}d_x\ge mD_0/4.
\]
Expanding a second moment and applying Cauchy--Schwarz yields
\begin{equation}\label{eq:residualcollision}
 \sum_{i,x,y\in A}g_{ix}g_{iy} W(x-y)
 =\sum_{i\in A,\ j} f(i,j)^2
 \ge \frac{m^2 D_0^2}{16nQ}\ge \frac{m^2}{16K}.
\end{equation}
Call a pair $(i,x)\in H^2$ good if $p_{ix}>0$ and
\[
 P_{ix}:=\sum_{y\in A}p_{iy}W(x-y)
 \ge P:=\eta n^2/(16K^{3/2}).
\]
The pairs in $H^2$ that are not good have total weight at most $\eta nD_0$.
Indeed take them as $G$ in \eqref{eq:residualcollision}.
Its left side is at most $mP$, giving $m\le16KP=\eta nD_0$.
Crucially, the definition of $P_{ix}$ retains all partners in $A$.

\smallskip\noindent\emph{Reciprocal weights.}
Define nonnegative functions on the ambient group by
\[
 R_-(t)=\sum_s p(s)^2p(s-t)^2,\qquad
 R_+(t)=\sum_{y\in A}p(t-y)^2 .
\]
Their total masses are $Q^2$ and $nQ$, respectively,
both at most $n^2$. For $p_{ix}>0$ define the positive cost
\[
 B_{ix}=\sum_{\substack{y\in A\\p_{iy}>0}} p_{iy}^2
 \left(\frac{1}{R_-(x-y)}+\frac{1}{R_+(x+y+i)}\right).
\]
Each denominator is positive by the contributions at
$s=i+x$ and $y$, respectively. We claim that
\begin{equation}\label{eq:cubicdata}
 \sum_{i,x\in A:\ p_{ix}>0}p_{ix}^2 B_{ix}\le 2n^2 .
\end{equation}
For the first term fix $x,y$. Summing
$p_{ix}^2p_{iy}^2$ over $i$ gives at most $R_-(x-y)$,
so its contribution is at most $n^2$. For the second term
fix $x$ and $s=i+y$, so $p_{iy}^2=p(s)^2$.
The sum of $p_{ix}^2=p(x+s-y)^2$ over possible $y$
is at most $R_+(x+s)$. Thus this contribution is at most
$nQ$.

\smallskip\noindent\emph{Counting each output once.}
Put $a=(1-\delta)n/\sqrt K$. For each $i$ list the good
pairs $(i,x)$ in nondecreasing order of $B_{ix}$, breaking
ties arbitrarily. Remove the first $\lceil a\rceil-1$ pairs
in each list, or all of a shorter list. Write $G'$ for the
pairs left over. Since each pair has weight at most one,
\[
 \sum_{(i,x)\in G'}p_{ix}
 \ge (1-2\eta)nD_0-(n-h)D_0/2-ha
 \ge(\delta-2\eta)n^2/\sqrt K ,
\]
where the last step uses $\delta\le1/2$.
Cauchy--Schwarz and \eqref{eq:cubicdata} imply
\begin{equation}\label{eq:cubicbudget}
 \sum_{(i,x)\in G'}B_{ix}^{-1}
 \ge(\delta-2\eta)^2 n^2/(2K).
\end{equation}

For $t>0$ let $U_i(t)$ consist of all good second entries
$x$ at $i$ with $B_{ix}^{-1}\ge t$, including those removed
above. For $x,x'\in U_i(t)$, apply Cauchy--Schwarz to
$P_{ix}$ using in turn the two reciprocals in $B_{ix'}$.
With $W^2$ denoting the pointwise square, this gives
\begin{align*}
 tP^2&\le\sum_{y\in A} W(x-y)^2R_-(x'-y)
       \le(W^2*R_-)(x-x'),\\
 tP^2&\le\sum_{y\in A} W(x-y)^2R_+(x'+y+i)
       \le(W^2*R_+)(x+x'+i).
\end{align*}
Here convolution uses counting measure and $R_-$ is even.
For fixed $i$, integrating the two superlevel counts over
$t>0$ charges each distinct output at most its convolution
weight divided by $P^2$. Hence
\[
 \int_0^\infty
 \big(|U_i(t)-U_i(t)|+|U_i(t)+U_i(t)|\big)\,dt
 \le \frac{2n^5}{KP^2}.
\]
On the other hand, every surviving pair in $G'$ contributes
over an interval of length $B_{ix}^{-1}$ on which the original
list has at least $\lceil a\rceil$ entries above threshold.
Consequently
\[
 \sum_i\int_{\{t>0:\,|U_i(t)|\ge a\}}|U_i(t)|\,dt
 \ge\sum_{(i,x)\in G'}B_{ix}^{-1}.
\]
Comparing with the upper bound summed over $i$ and using
\eqref{eq:cubicbudget}, some $U=U_i(t)$ of size at least $a$
therefore satisfies
\[
 \frac{|U-U|+|U+U|}{|U|}
 \le \frac{4n^4}{(\delta-2\eta)^2 P^2}
 \le 2^{18}\delta^{-4}K^3 .
\]
Since $\delta=\varepsilon/2$, this also implies \eqref{eq:cubic}.
\end{proof}

\section{Progression-free subsets of vector spaces}\label{sec:cap}

Let $q$ be an odd prime. A set is progression-free if $x+z=2y$
among its elements implies $x=y=z$. Define
\[
 J_q=\inf_{0<z<1} z^{-(q-1)/3}\sum_{i=0}^{q-1}z^i,\qquad
 \theta=\theta_q=1-\frac{\log J_q}{\log q},\qquad \nu=1-\theta .
\]
Here $1<J_q<q$, as seen from the limit at zero and the derivative
at one. The polynomial estimate of Ellenberg and Gijswijt
\cite[Theorem~4 of the preprint and its proof]{EG} bounds the size of a progression-free
subset of $\F_q^t$ by $J_q^t$. Indeed the number of monomials of individual degrees
at most $q-1$ and total degree at most $(q-1)t/3$ is at most $z^{-(q-1)t/3}(\sum z^i)^t$.
The constant factor in the polynomial bound disappears by applying
it to Cartesian powers.

\begin{proposition}[{\cite[Proposition~13.18]{Song}}]\label{prop:capenergycompression}
If $\varnothing\ne A\subseteq\F_q^r$ is progression-free, then
$|A|\le |A+A|^\nu$.
\end{proposition}
\begin{proof}
For completeness, let $B=A^j$ and $t=\lceil\log_q(2|B+B|)\rceil$.
Choose a uniformly random linear map from $\F_q^{rj}$ to $\F_q^t$.
For each $x\in B$ remove $x$ if the image of $2x$ agrees with
the image of some other member of $B+B$. The probability is at
most $|B+B|q^{-t}\le1/2$. The map is injective on the remaining
points, by applying this test to their doubles. Any progression
of their images lifts to one of the original points, by the
test at its middle point. Hence
$|A|^j/2\le J_q^t\le(2q|A+A|^j)^\nu$. Take $j$th roots.
\end{proof}

\begin{corollary}\label{cor:bettercapenergy}
For every such $A$, writing $n=|A|$, we have
\[
 \frac{E_2(A)}{n^3}\le n^{-\theta/(3\nu+\theta/2)}.
\]
If $q,r\to\infty$ and $n\ge q^{r-O(1)}$, then
\begin{equation}\label{eq:decay}
 \frac{E_2(A)}{n^3}\le\exp\big(-(\kappa_0/3-o(1))r\big),
 \quad
 \kappa_0=\sup_{u>0}
 \left(\log\frac{u}{1-e^{-u}}-\frac{u}{3}\right).
\end{equation}
\end{corollary}
\begin{proof}
Set $K=n^3/E_2(A)$ and apply Theorem~\ref{thm:simultaneous}
to $A^j$ with $\varepsilon=1/2$. The resulting set $U$ has
$|U|\ge n^j/(2K^{j/2})$. By the proposition,
\[
 |U|^\theta\le (|U+U|/|U|)^\nu\le(2^{32}K^{3j})^\nu .
\]
Taking $j$th roots and sending $j$ to infinity gives
$n^\theta\le K^{3\nu+\theta/2}$. For each fixed $u>0$ use
$z=e^{-u/q}$ in $J_q$ and a Riemann sum to obtain
\[
 \liminf_{q\to\infty}\theta\log q
 \ge \log\frac{u}{1-e^{-u}}-\frac{u}{3}.
\]
Also $J_q\ge(q-1)/3$ from the terms with $i\le(q-1)/3$,
so $\theta\to0$. The density assumption now gives
$\theta\log n/r\ge\kappa_0-o(1)$, as required.
\end{proof}

The function in \eqref{eq:decay} has derivative
$1/u-1/(e^u-1)-1/3$ and second derivative
$-1/u^2+1/(4\sinh^2(u/2))<0$.
Its maximum occurs at $u=2.14912579\ldots$, giving
$\kappa_0=0.1726472572\ldots$.
Thus $\kappa_0/3=0.0575490857\ldots$ replaces
$\kappa_0/4$ in \cite[pp.~104--106]{Song}.
In the quotient construction of \cite[Proposition~13.17]{Song},
write $m=d-1$, $\log q=\beta d+o(d)$ and $r/m\to\alpha\in(0,1)$.
The gain factor at order two is asymptotic to $h E_2(A)/n^3$,
where $\log h=\beta r+o(r)$. The four-position test there
excludes every nonconstant three-term progression. Thus under
the stated density assumption the gain factor is at most
$\exp((\beta-\kappa_0/3+o(1))r)$. This excludes a fixed
exponential gain by that construction when $\beta\le\kappa_0/3$.

\section{Testing a set against a probability law}

\subsection{Mixed energy and higher moments}
\label{sec:mixedmoment}

The weights used to test $A$ can come from an arbitrary probability law.
Let $A$ be a finite nonempty subset of an abelian group, $n=|A|$,
$\mu_A=\ind_A/n$, and $f$ a finitely supported probability law on the
group. Use counting measure for all norms and convolutions. Put
\[
 u=n\|\mu_A*f\|_2^2,\qquad v=n\|f\|_2^2,\qquad
 w=n\|f*f\|_2^2,\qquad K_j=\frac{n^{2j-1}}{E_j(A)} .
\]

\begin{lemma}\label{lem:weightedtest}
For these $A$ and $f$ there is a nonempty $U\subseteq A$ with
\begin{equation}\label{eq:mixedextraction}
 |U|\ge\frac{nu}{64v},\qquad
 \frac{|U+U|+|U-U|}{|U|}\le 2^{16}\frac{v w}{u^4}.
\end{equation}
\end{lemma}

\begin{proof}
Write $I=\operatorname{supp} f$, $\widetilde f(t)=f(-t)$ and put
\[
 \begin{gathered}
 p=\ind_A*f,\qquad W_f=f*\widetilde f,\qquad
 E_f=\sum_t W_f(t)^2=\|f*f\|_2^2,\\
 L=\sum_i f(i)^2,\qquad M=\sum_s p(s)^2 .
 \end{gathered}
\]
In particular $u=M/n$, $v=nL$, $w=nE_f$. We use $f(i)$ to
weight the collision count in row $i$ and $f(i)^2$ to weight
the final summation over rows.

For $i\in I$ and $x\in A$ let $p_{ix}=p(i+x)$ and
$d_x=\sum_{i\in I} f(i)p_{ix}$. The pairs $(i,x)$ have total
weight $\sum_{i,x} f(i)p_{ix}=M$. Retain the pairs for which
$d_x\ge M/(2n)$, of total weight at least $M/2$.
Choose any subcollection of these retained pairs. Let $g_{ix}$ be
$p_{ix}$ on this subcollection and zero elsewhere, and write
$m=\sum_{i,x} f(i)g_{ix}$. For $F(i,t)=\sum_{x\in A}g_{ix}f(t-x)$
we have
\[
 \sum_{i,t}f(i)p(t)F(i,t)=\sum_{i,x} f(i)g_{ix}d_x\ge mM/(2n).
\]
By Cauchy--Schwarz with weights $f(i)$,
\[
 \sum_{i,x,y}f(i)g_{ix}g_{iy}W_f(x-y)
 =\sum_{i,t}f(i)F(i,t)^2\ge \frac{m^2M}{4n^2}.
\]
Call a retained pair good if
\[
 \sum_{y\in A} p_{iy}W_f(x-y)\ge P:=\frac{M^2}{16n^2}.
\]
For the subcollection of failing pairs the collision sum is at most
$mP$, hence $m\le M/4$. The good pairs have weight at least $M/4$.

Define
\[
 R_-(t)=\sum_s p(s)^2p(s-t)^2,\qquad
 R_+(t)=\frac Mn\sum_{y\in A}p(t-y)^2 .
\]
Each function has mass $M^2$. For $i\in I$ and $x\in A$ let
\[
 B_{ix}=\sum_{y\in A}p_{iy}^2
 \left(\frac1{R_-(x-y)}+\frac1{R_+(x+y+i)}\right).
\]
Since $p_{ix}\ge f(i)>0$, every denominator is positive. We have
$\sum_{i,x}p_{ix}^2 B_{ix}\le2n^2$.
Indeed for given $x,y$ the sum of $p_{ix}^2p_{iy}^2$ over $i$
is at most $R_-(x-y)$. For the other term fix $x$ and $s=i+y$.
Summing $p_{ix}^2=p(x+s-y)^2$ over the possible $y$ gives at most
$nR_+(x+s)/M$, leaving $np(s)^2/M$ for each $x,s$.

Order the good pairs in each row by increasing $B_{ix}$. Temporarily
remove the first $\lceil a\rceil-1$ pairs, or all pairs of a shorter
row, where $a=M/(64nL)$. For the set $\mathcal D$ of removed pairs,
\[
 \sum_{(i,x)\in\mathcal D}f(i)p_{ix}
 \le\left(aL\sum_{i\in I,x\in A}p_{ix}^2\right)^{1/2}
 \le \sqrt{aLnM}=M/8 .
\]
Here for each $x$ the map $i\mapsto i+x$ is injective.
For the remaining good pairs $\mathcal G$ another application of
Cauchy--Schwarz gives
\[
 \sum_{(i,x)\in\mathcal G}\frac{f(i)^2}{B_{ix}}
 \ge \frac{(M/8)^2}{2n^2}.
\]

For $t>0$ let $U_i(t)$ consist of all good second entries $x$ at $i$
with $1/B_{ix}\ge t$, including the temporarily removed ones.
As in Theorem~\ref{thm:simultaneous}, Cauchy--Schwarz with the two
reciprocals in $B_{ix'}$ gives, for $x,x'\in U_i(t)$,
\[
 tP^2\le (W_f^2*R_-)(x-x'),\qquad
 tP^2\le (W_f^2*R_+)(x+x'+i).
\]
The squares here are pointwise. Integrating the two output counts
in each row and summing with weights $f(i)^2$ costs at most
$2L E_f M^2/P^2$. The correspondingly weighted integral of
$|U_i(t)|$ on levels of size at least $a$ is at least
$M^2/(128n^2)$, since each $(i,x)\in\mathcal G$ contributes
throughout $0<t\le 1/B_{ix}$. The quotient of the bounds is
$2^{16}Ln^6 E_f/M^4=2^{16}vw/u^4$.
\end{proof}

\begin{theorem}\label{thm:mixedmoment}
Suppose $\varnothing\ne A\subseteq\F_q^r$ contains no nonconstant three-term
progression and $q$ is an odd prime. Write $\theta=\theta_q$.
For every probability law $f$ on the ambient space,
\begin{equation}\label{eq:mixedmoment}
 n^\theta u^{4-3\theta}\le v w^{1-\theta}.
\end{equation}
In particular, for every integer $j\ge1$,
\begin{equation}\label{eq:highermoments}
 n^\theta K_j K_{2j}^{1-\theta}\le K_{j+1}^{4-3\theta},
 \qquad
 n^\theta K_j\le K_{j+1}^{3-2\theta}.
\end{equation}
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:capenergycompression} to the set
$U$ from Lemma~\ref{lem:weightedtest}. This gives
\[
 (nu/(64v))^\theta\le (2^{16}vw/u^4)^{1-\theta}.
\]
For $A^h$ and $f^{\otimes h}$ the four quantities $n,u,v,w$
are each raised to the power $h$. Taking $h$th roots and letting
$h\to\infty$ proves \eqref{eq:mixedmoment}. With $f=\mu_A^{*j}$
we have $u=1/K_{j+1}$, $v=1/K_j$ and $w=1/K_{2j}$.
Use $K_{2j}\ge K_{j+1}$ by Young's inequality for the second
bound in \eqref{eq:highermoments}.
\end{proof}

\subsection{Decay at higher orders}
The recurrence admits an explicit comparison at fixed $q$.
Put $\lambda=4-3\theta$, $\nu=1-\theta$,
$C=\theta\log n/(2\nu)$, and $y_j=(C-\log K_j)_+$.
The identity $(\lambda-1-\nu)C=\theta\log n$ lets us subtract
the logarithmic version of \eqref{eq:highermoments} from the
corresponding equality for $C$. Taking positive parts gives
$\lambda y_{j+1}\le y_j+\nu y_{2j}$, with $0\le y_j\le C$.
Set
\[
 b_0=1/\lambda,\quad b_{i+1}=b_i^2,\quad a_0=1,\quad
 a_{i+1}=\frac{\nu a_i}{\lambda b_{i+1}-1},
 \qquad L_j=\sum_{i\ge0}a_i b_i^j\quad(j\ge2).
\]
These alternating series are positive, since successive
absolute terms have ratio at most
$\nu/(\lambda(\lambda-1))=1/(3\lambda)$.
As $\lambda b_0=1$, we find
\[
 \lambda L_{j+1}-L_j
 =\sum_{i\ge1}(\lambda b_i-1)a_i b_i^j
 =\nu\sum_{i\ge1}a_{i-1} b_{i-1}^{2j}=\nu L_{2j}.
\]
Hence
\begin{equation}\label{eq:momentdecay}
 \log K_j\ge C-\frac{L_j}{L_2}(C-\log K_2)_+\qquad(j\ge2).
\end{equation}
Indeed the supremum of $(y_j-y_2 L_j/L_2)_+$ is finite,
and since the term at $j=2$ is zero this supremum is at most
$(1+\nu)/\lambda<1$ times itself.

For $q,r\to\infty$ and $n\ge q^{r-O(1)}$, we have
$\theta\to0$, $C/r\ge\kappa_0/2-o(1)$ and
$(\log K_2)/r\ge\kappa_0/3-o(1)$ by
Corollary~\ref{cor:bettercapenergy}. Write $s$ for the value
of $L_3/L_2$ at $\theta=0$. The first four terms and the
alternating remainder give $0.26695056<s<0.26695057$.
Uniform convergence near zero gives $L_3/L_2\to s\in(0,1)$.
For such ratios the right side of \eqref{eq:momentdecay} at
$j=3$ is nondecreasing in both
$C$ and $\log K_2$. Hence
\[
 \frac{\log K_3}{r}\ge
 \left(\frac12-\frac{s}{6}\right)\kappa_0-o(1)
 =0.07864224\ldots-o(1).
\]
In particular if $1/K_2\ge\exp(-\beta r)$ with $\beta<\kappa_0/2$,
\[
 \frac{E_3(A)/n^5}{E_2(A)/n^3}\le
 \exp\big(-((1-s)(\kappa_0/2-\beta)-o(1))r\big).
\]
This separates the second and third energies on that range.
It does not by itself improve the bound on $1/K_2$.

\section{Restricted sums and subcubic growth}
\subsection{Extraction from a dense graph of restricted sums}
\label{sec:restricted17}

There is another way to use a test set. The following estimate
is useful when many sums are prescribed and both the target
and one summand have low energy. It is asymmetric in the sizes
of the two summands.

For comparison, after reflection,
\cite[Corollary~2.4]{Zhi} gives a difference-set ratio
$\ll_\xi n^4/(\delta^6N^2M^2)$ at size at least
$(1-\xi)\delta N$, for fixed $0<\xi<1/2$. The following
estimate retains the energies of the target and the second
input, controls both signs and has a different cost in $\delta$.

\begin{theorem}\label{thm:restricted17}
Let $X,Y,A$ be nonempty finite subsets of an abelian group,
of sizes $N,M,n$, respectively. Suppose that at least
$\delta NM$ ordered pairs $(x,y)\in X\times Y$ satisfy
$x+y\in A$, where $0<\delta\le1$. Then some $U\subseteq X$
satisfies
\[
 |U|\gg\delta^2 N,\qquad
 \frac{|U+U|+|U-U|}{|U|}
 \ll\frac{\delta^{-12}E_2(A)}{N^2M^4}
\min\left(E_2(A),\frac{n^2}{M^2}E_2(Y)\right).
\]
\end{theorem}

\begin{proof}
Write $W(t)=r_{A-A}(t)$. Retain the $x\in X$ having at
least $\delta M/2$ partners. For each ordered pair $i,j\in Y$, allowing $i=j$, let
$L_{ij}$ consist of the retained $x$ satisfying
$x+i,x+j\in A$. At least $\delta NM/2$ pairs remain, so
$\sum_{i,j}|L_{ij}|\ge\delta^2NM^2/4$ by Cauchy--Schwarz.
Moreover
\[
 \sum_{i,j\in Y}\sum_{x,y\in L_{ij}} W(x-y)^{-2}\le N^2.
\]
Indeed for each fixed $x,y$ the number of choices of each
of $i,j$ is at most $W(x-y)$, and a zero denominator never
occurs. Thus after discarding entries $x$ whose sum over $y$
exceeds $8N/(\delta^2M^2)$, some row contains a set $Z$ of
size $s\ge\delta^2 N/8$. On this set
\begin{equation}\label{eq:rowbudget17}
 \sum_{y\in Z} W(x-y)^{-2}\le 8N/(\delta^2M^2)
 \qquad(x\in Z).
\end{equation}

Minimize $D=\|\mu*\mu\|_2^2$ over probability laws supported
on $Z$ with $\|\mu\|_\infty\le2/s$. A minimum exists by
compactness. Every such law satisfies
\[
 \|\mu*\ind_Y\|_2^2\ge\frac{\delta^2 M^2}{4n},
 \qquad
 D\ge\frac{\delta^4 M^4}{16n^2 E_2(Y)}.
\]
The first bound counts the mass on $A$. The second follows
by applying Cauchy--Schwarz to the inner product of the
two autocorrelations. The same incidences also give a dual estimate.
Indeed $\sum_{y\in Y}(\widetilde\mu*\ind_A)(y)\ge\delta M/2$,
where $\widetilde\mu(t)=\mu(-t)$. Hence
\[
 \sqrt{D E_2(A)}\ge\|\widetilde\mu*\ind_A\|_2^2
 \ge\delta^2 M/4,\qquad
 D\ge\frac{\delta^4 M^2}{16 E_2(A)}.
\]

Use a minimizing law and put $V=\mu*\mu$,
$R=\mu*\widetilde\mu$, where $\widetilde\mu(t)=\mu(-t)$.
One quarter of the derivative of $D$ in coordinate $x$ is
\[
 P(x)=\sum_y\mu(y)V(x+y)=\sum_y\mu(y)R(x-y).
\]
The $\mu$-average of $P$ is $D$. Moving mass from any
positive coordinate to any coordinate $x\in Z$ with
$\mu(x)<2/s$ cannot decrease $D$ to first order. Hence at
each such $x$ we have $P(x)\ge D$. Let $U$ consist of these
coordinates, so $|U|\ge s/2$.

For $x,x'\in U$, Cauchy--Schwarz and
\eqref{eq:rowbudget17} give
\begin{align*}
 D^2&\le \frac{32N}{s^2\delta^2M^2}
        (V^2*W^2)(x+x'),\\
 D^2&\le \frac{32N}{s^2\delta^2M^2}
        (R^2*W^2)(x-x').
\end{align*}
Here the squares are pointwise. For example in the first
line pair $V(x+y)W(x'-y)$ with $\mu(y)/W(x'-y)$ and sum
over $y\in Z$. Each convolution has total mass $D E_2(A)$.
Sum over distinct outputs and divide by $|U|$. The result is
\[
 \frac{|U+U|+|U-U|}{|U|}
 \ll \frac{N E_2(A)}{s^3\delta^2M^2 D}
 \ll\frac{\delta^{-12}E_2(A)}{N^2M^4}
 \min\left(E_2(A),\frac{n^2}{M^2}E_2(Y)\right).
\]
\end{proof}

\subsection{A subcubic bound under a condition on large multiplicities}
\label{sec:conditional17}

Let $A$ have size $n>0$ in an abelian group, and write
$E_2(A)=n^3/K$. For $a\ge0$ and either choice of sign define
\[
 H_{\pm,a}(A)=\frac1{E_2(A)}\sum_{t:\ r_{A\pm A}(t)>nK^{-1+a}}
                   r_{A\pm A}(t)^2 .
\]
Here $r$ counts ordered representations. The next result
excludes some possible examples with energy spread over many
sums. It does not assume a representation by graphs.

\begin{theorem}\label{thm:conditional17}
Fix $a\ge0$, $g,\epsilon>0$ with
$40a+7g<1$. Suppose $H_{+,a}(A)\le K^{-4a-\epsilon}$.
There is a subset $U\subseteq A$ such that
\[
 |U|\gg n K^{-2.145},\qquad |U+U|\ll K^{3-g}|U|.
\]
If also $H_{-,a}(A)\le K^{-4a-\epsilon}$, the set $U$ can be
chosen with $|U-U|\ll K^{3-g}|U|$. Constants may depend on
the three fixed parameters.
\end{theorem}

\begin{proof}
Fix $0<\eta<0.0005$ small enough that
$40a+7g+18\eta<1$. For bounded $K$ use
Theorem~\ref{thm:simultaneous}. For large $K$ write
$\lesssim$ for an inequality up to powers of $\log(3K)$,
and analogously for $\gtrsim$.
By the first moment, the sums of multiplicity below $n/(4K)$
contribute at most $E_2(A)/4$. Split the multiplicities
from $n/(4K)$ to $nK^{-1+a}$ into dyadic layers and
take one layer $S$ carrying $\gtrsim E_2(A)$, with
multiplicities within a factor four of $nK^{-1+b}$,
$0\le b\le a$. Thus
\[
 |S|\ll n K^{1-2b},\qquad
 \sum_{i\in A}|B_i|\gtrsim n^2 K^{-b},
 \qquad B_i=\{x\in A:i+x\in S\}.
\]

\smallskip\noindent\emph{Rare differences in the sum layer.}
Set
\[
 v=4b+a+\eta,\qquad h=g-2b+\eta.
\]
Put $R(d)=r_{S-S}(d)$. A triple $i\in A$, $x,y\in B_i$
is bad if $R(x-y)<nK^{h}$. Suppose first that there
are at least $n^3 K^{-v}$ bad triples.
For a bad difference $d$ put
\[
 X_d=\{x\in A:x-d\in A\},\qquad
 Y_d=\{s\in S:s-d\in S\}.
\]
The triples with $x-y=d$ are precisely pairs
$(x,s)\in X_d\times Y_d$ with $s-x\in A$, via $s=i+x$.
Writing $N_d=|X_d|$, $M_d=|Y_d|$, we have
\[
 \sum_d N_d\le n^2,\qquad
 \sum_d M_d\le |S|^2\ll n^2 K^{2-4b},\qquad
 \sum_d N_d M_d\le n^3 K^{h},
\]
with sums restricted to bad differences.
Consequently for some $d$ the proportion $\sigma$ of these
pairs satisfies
\[
 \sigma N_d\gg nK^{-2+4b-v},\qquad
 \sigma M_d\gg nK^{-v},\qquad \sigma\gg K^{-h-v}.
\]
Indeed the three displayed upper bounds control the cost of
discarding all differences failing any one of these tests,
in the order second, first, third.

Apply Theorem~\ref{thm:restricted17} to $-X_d,Y_d,A$
and reflect the output. Its size is
$\gg\sigma^2N_d\gg nK^{-2+4b-2v-h}\ge nK^{-2.145}$ up to a
constant, since $4a+g\le1/7$ and $3\eta<0.0015$.
Using the first term of the minimum, both ratios are bounded
by a constant times
\[
 \sigma^{-6}K^{-2}
 \frac{n^6}{(\sigma N_d)^2(\sigma M_d)^4}
 \ll K^{2-8b+12v+6h}.
\]
The exponent is $2+28b+12a+6g+18\eta<3-g$.

\smallskip\noindent\emph{A row with few bad partners.}
We may now assume there are fewer than $n^3K^{-v}$
bad triples. Write $D=n^{-1}\sum_i |B_i|$.
Discard incidences $(i,x)$ with $|B_x|< D/4$,
losing at most a quarter of the incidences. Also discard
those with more than $nK^{-3b-a-\eta/2}$ bad partners $y\in B_i$.
These cost at most $n^2 K^{-b-\eta/2}=o(nD)$.
Some row has a set $Z$ of $s\ge D/2$ remaining entries.
As in Theorem~\ref{thm:restricted17}, minimize
$J=\|\mu*\mu\|_2^2$ over probability laws on $Z$ with
$\|\mu\|_\infty\le2/s$. The mass of $\mu*\ind_A$ on $S$
is at least $D/4$. Cauchy--Schwarz gives
\[
 J\ge\frac{D^4}{256|S|^2 E_2(A)}\gtrsim\frac1{nK}.
\]
For $V_+=\mu*\mu$ and $V_-=\mu*\widetilde\mu$ the same
derivative argument gives
$\sum_y\mu(y)V_\pm(x\pm y)\ge J$ for both signs at
every $x\in Z$ with $\mu(x)<2/s$. There are at least $s/2$
such entries.

Use the plus sign below, and also the minus sign if its tail
condition is imposed. Delete from each derivative sum the
terms with $r_{A\pm A}(x\pm y)>nK^{-1+a}$. For each sign
the total cost over $x\in Z$ is at most
\[
 (2/s)^3K^{-4a-\epsilon}E_2(A)=o(sJ),
\]
since $s\gtrsim nK^{-b}$ and $b\le a$.
Thus some $U$ of size at least $s/3$ retains at least $3J/4$
in each required sum. For $x,x'\in U$ discard also the bad
partners of $x'$. This costs at most
\[
 nK^{-3b-a-\eta/2}(2/s)^3 nK^{-1+a}=o(J).
\]
On the remaining terms $R(x'-y)\ge nK^h$.
Cauchy--Schwarz and evenness of $R$ now give
\[
 J^2/4\le \frac{4}{snK^h}(V_\pm^2*R)(x\pm x').
\]
The total mass of the convolution is $J|S|^2$. Thus
\[
 \frac{|U\pm U|}{|U|}\ll
 \frac{|S|^2}{s^2nK^hJ}\lesssim K^{3-2b-h}=K^{3-g-\eta}.
\]
The slack absorbs the logarithms.
\end{proof}

For example $a=0.002$, $\epsilon=0.002$ and $g=0.131$
are admissible. For $A\subseteq\F_q^r$ without a nonconstant
three-term progression, the sum condition with these parameters
alone therefore implies
\[
 \frac{E_2(A)}{|A|^3}
 \ll n^{-\theta_q/(2.869(1-\theta_q)+2.145\theta_q)} .
\]
Indeed apply Proposition~\ref{prop:capenergycompression} to
the extracted set. In particular when $q,r\to\infty$ and
$n\ge q^{r-O(1)}$ this ratio is at most
$\exp(- (\kappa_0/2.869-o(1))r)$.
The larger exponent here depends on the hypothesis on
$H_{+,a}$, which has not been established for general sets.

\section{Energy bounds from representation counts}
\subsection{A bound from typical representation counts}
A separate unconditional refinement is available when the
representation counts concentrate at high values. It uses
both signs, with different weights. Let $A$ be as in
Proposition~\ref{prop:capenergycompression}, $n=|A|$,
$K=n^3/E_2(A)>1$ and $\theta=\theta_q$. Define
\[
 b_\pm=\frac{1}{E_2(A)\log K}\sum_{t:r_{A\pm A}(t)>0}
 r_{A\pm A}(t)^2\log\frac{K r_{A\pm A}(t)}{n}.
\]
Both lie in $[0,1]$ by Jensen applied to the reciprocal
under the squared-count distribution and by $r_{A\pm A}\le n$.
We have
\begin{equation}\label{eq:entropy17}
 n^\theta\le K^{(1-b_+)\theta+(4-2b_+-4b_-)(1-\theta)}.
\end{equation}

Indeed choose a uniform solution $x+x'=y+y'$ in $A^4$.
Its sum has distribution proportional to $r_{A+A}^2$, and
$x-y$ has distribution proportional to $r_{A-A}^2$.
Pass to $j$ independent copies, that is, to $A^j$. With
probability $1-o(1)$ the sum has multiplicity at least
$(nK^{-1+b_+})^j\exp(-o(j))$ and the difference lies in
the symmetric set $D$ of differences of multiplicity at least
$(nK^{-1+b_-})^j\exp(-o(j))$. This follows from the weak law
for the two log counts, for example with error $j^{2/3}$.
By the second moment $|D|\le(nK^{1-2b_-})^j\exp(o(j))$.
Conditioning on the sum, there is a fiber
$F=A^j\cap(s-A^j)$ of at least the stated sum multiplicity
with all but $o(|F|^2)$ ordered pairs having difference in $D$.
Keep the points with at most $|F|/4$ exceptional partners.
The resulting set $U=s-U$ has size $(1-o(1))|F|$ and each
difference of $U$ has at least $|F|/2$ representations in
$D-D$. Thus $|U+U|=|U-U|\le2|D|^2/|F|$.
Apply Proposition~\ref{prop:capenergycompression} and take
$j$th roots to obtain \eqref{eq:entropy17}.

The coefficient of $\theta$ in the exponent on the right of
\eqref{eq:entropy17} can even be reduced to
$1-\max(b_+,b_-)$. To see this, condition the same tuple
on $d=x-y$ instead. Then $x,y'$ are independent uniform
entries of $F=A^j\cap(d+A^j)$. With a suitable $d$ this set
has size at least $(nK^{-1+b_-})^j\exp(-o(j))$, and for all
but $o(|F|^2)$ pairs $(x,y')$ both $x-y'\in D$ and
$x+y'-d\in S$ hold. Here $S$ is the set of sums of at least
the typical multiplicity used above, with
$|S|\le(nK^{1-2b_+})^j\exp(o(j))$. This follows from the
same weak law and symmetry in $y,y'$. Keep a subset $U$ of
$(1-o(1))|F|$ vertices with at most $|F|/4$ exceptional
partners each. For $x,w\in U$, at least $|F|/2$ choices of
$z\in F$ give
$x+w-d=(x-z)+(w+z-d)\in D+S$. This gives the same expansion
exponent $4-2b_+-4b_-$ with size exponent $1-b_-$.

In particular, in the dense regime, if $b_++2b_-\ge
1/2+\epsilon$ for fixed $0<\epsilon<1/2$, this gives
$\log K/r\ge\kappa_0/(3-2\epsilon)-o(1)$.
Thus a sequence attaining $\log K/r\to\kappa_0/3$ would
require both $b_++2b_-\le1/2+o(1)$ and $H_{+,0.002}(A)>K^{-0.01}$
eventually, by Theorem~\ref{thm:conditional17}.

\subsection{Bounds without a multiplicity tail assumption}
\label{sec:nontail18}

Write $\theta=\theta_q$, $\nu=1-\theta$ and
$b=\min(b_+,b_-)$ with the two logarithmic means from
\eqref{eq:entropy17}. We first give a uniform finite-field
improvement. We then obtain a power saving over the cubic
exponent on two ranges of $b$. None of the estimates in this
subsection assumes an upper bound on $H_{\pm,a}$.

\begin{theorem}\label{thm:uniform18}
For every odd prime $q$ and every nonempty $A\subseteq\F_q^r$
without a nonconstant three-term progression, we have
\begin{equation}\label{eq:finite18}
 \frac{E_2(A)}{|A|^3}
 \le |A|^{-\theta/(3\nu+\theta/(6-4\theta))}.
\end{equation}
More precisely if $n=|A|$ and $K=n^3/E_2(A)>1$, then
\begin{equation}\label{eq:envelope18}
 n^\theta\le K^{\min(3\nu+b\theta,\ (4-6b)\nu+(1-b)\theta)} .
\end{equation}
\end{theorem}

\begin{proof}
If $K=1$, every $x+y-z$ with $x,y,z\in A$ belongs to $A$,
so $n=1$ by the progression test. Assume $K>1$.

Take Cartesian powers of $A$, denoting the new size and
energy parameter again by $n,K$. The numbers $b_\pm$ are
unchanged since the squared-count laws tensorize and the
logarithms add. In this subsection, while working on powers,
$\lesssim$ permits a factor $K^{o(1)}$ as the power tends
to infinity with the original set fixed. Write $\asymp_*$ for
two inequalities of this kind. For a sign $\sigma=\pm1$
attaining $b$ there is a set $S$ of values of $x+\sigma i$
with multiplicities $nK^{-1+b+o(1)}$ carrying at least half
the energy, by the weak law as in \eqref{eq:entropy17}.
Write
\[
 B_i=\{x\in A:x+\sigma i\in S\},\quad
 D=n^{-1}\sum_{i\in A}|B_i|,\qquad R(d)=r_{S-S}(d).
\]
Thus $|S|\asymp_* nK^{1-2b}$ and $D\asymp_* nK^{-b}$.

\smallskip\noindent\emph{A common estimate for one or more rows.}
Consider a set $Z$ of size $s>0$ in some $B_i$ with each
$x\in Z$ belonging to at least $D/4$ rows. Suppose that
\[
 \sum_{y\in Z}1/R(x-y)\le L\qquad (x\in Z).
\]
All denominators are positive. Minimize $J=\|\mu*\mu\|_2^2$
over probability laws on $Z$ with $\|\mu\|_\infty\le 2/s$.
As in Theorem~\ref{thm:restricted17}, the mass of
$\mu*\ind_{\sigma A}$ on $S$ gives
$J\ge D^4/(256|S|^2E_2(A))\gtrsim1/(nK)$.
For each unsaturated $x$, the derivative estimate gives
$\sum_y\mu(y)(\mu*\mu)(x+y)\ge J$.
For another unsaturated $x'$, insert $R(x'-y)$ and apply
Cauchy--Schwarz to get
\[
 J^2\le \frac{4L}{s^2}\big((\mu*\mu)^2*R\big)(x+x').
\]
The convolution has total mass $J|S|^2$. The unsaturated
coordinates form a set $U$ with
\begin{equation}\label{eq:row18}
 |U|\ge s/2,\qquad
 \frac{|U+U|}{|U|}\ll\frac{L|S|^2}{s^3 J}.
\end{equation}

\smallskip\noindent\emph{A single row.}
For fixed $x,y\in A$ the number of rows containing both
is at most $R(x-y)$. Hence
\[
 \sum_{i\in A}\sum_{x,y\in B_i}1/R(x-y)\le n^2 .
\]
Discard incidences at vertices in fewer than $D/4$ rows,
and incidences whose reciprocal sum within their row exceeds
$4n/D$. At least $nD/2$ incidences remain. In some row
$s\ge D/2$ remain, and \eqref{eq:row18} with $L=4n/D$
gives expansion $\lesssim K^3$. Apply
Proposition~\ref{prop:capenergycompression} to $U$ and take
roots. This proves the first bound in \eqref{eq:envelope18}.
The other follows from \eqref{eq:entropy17}, since
$b_++2b_-\ge 3b$. The two affine exponents intersect at
$b=1/(6-4\theta)$, giving \eqref{eq:finite18}.
\end{proof}

The coefficient $1/(6-4\theta)$ of $\theta$ replaces $1/2$ in
Corollary~\ref{cor:bettercapenergy}. This improves the bound
for each fixed field and $n>1$. The saving in the denominator
is of order $\theta$ as $q\to\infty$, so this step leaves the
leading constant $\kappa_0/3$ unchanged.

\begin{theorem}\label{thm:two18}
For $n,K,b$ as in Theorem~\ref{thm:uniform18}, with $K>1$ and $b\le3/40$,
\begin{equation}\label{eq:tworow18}
 n^\theta\le K^{(2+g)\theta+(3-g)\nu}
 \qquad\left(0\le g\le\frac{3-40b}{17}\right).
\end{equation}
\end{theorem}

\begin{proof}
Take the same powers and the same rows as in
Theorem~\ref{thm:uniform18}. The new feature is to count
a pair of common rows with repetition. Set
\[
 C=\sum_{i,j\in A}\sum_{x,y\in B_i\cap B_j}R(x-y)^{-1}.
\]
All denominators here are positive.

Suppose first that $C\le n^3K^{-4b-g}$.
Discard vertices $x$ belonging to fewer than $D/4$ rows.
At least $3nD/4$ incidences remain, hence at least
$9nD^2/16$ triples $(i,j,x)$ with $x$ retained in both rows.
Exclude triples having
$\sum_{y\in B_i\cap B_j}1/R(x-y)>4C/(nD^2)$.
Some double row then has a remaining set $Z$ of size
$s\gg D^2/n$. Use \eqref{eq:row18} with $L=4C/(nD^2)$.
The expansion ratio is at most a constant times
$C|S|^2/(s^3nD^2J)\lesssim K^{3-g}$, and
$s\gtrsim nK^{-2b}$.

Suppose instead that $C>n^3K^{-4b-g}$. Write
$X_d=A\cap(d+A)$, $Y_d=S\cap(d+S)$, and $M_d=|Y_d|$.
For $x\in X_d$ let $l_{d,x}$ be the number of $t\in Y_d$
with $t-x\in\sigma A$. Counting ordered pairs of rows gives
\[
 C=\sum_{d:M_d>0}\sum_{x\in X_d}\frac{l_{d,x}^2}{M_d}.
\]
Partition positive $l_{d,x}/M_d$ into dyadic classes.
There are $O(1+\log n)$ classes, a subpower loss along the
Cartesian powers. In one class, writing $X'_d$ for its
vertices and $\lambda$ for its lower endpoint, we have
$\sum_d\lambda^2 |X'_d|M_d\gtrsim n^3 K^{-4b-g}$.
Since $\sum_d M_d=|S|^2$ and $\sum_d|X'_d|\le n^2$,
some $d$ simultaneously satisfies
\[
 \lambda^2 |X'_d|\gtrsim nK^{-2-g},\qquad
 \lambda^2 M_d\gtrsim nK^{-4b-g}.
\]
Indeed discard the terms falling below one quarter of
the class total divided by the corresponding mass bound.

\smallskip\noindent\emph{A dual estimate with truncation.}
The graph on $-X'_d,Y_d$ with sums in $\sigma A$ has density
at least $\lambda$. Write $W=r_{A-A}$, set
$L=\lambda^2M_d/8\gtrsim nK^{-4b-g}$
and define $h$ by
\[
 \sum_{w: W(w)\ge L}W(w)^2=K^{-h} E_2(A).
\]
In the application of Theorem~\ref{thm:restricted17}, every
admissible law $\mu$ in the minimization satisfies
\[
 \sum_{x,y}\mu(x)\mu(y)W(x-y)\ge \lambda^2 M_d/4=2L.
\]
The summands with $W(x-y)<L$ contribute at most $L$.
Cauchy--Schwarz against the remaining part of $W$ gives
$\|\mu*\mu\|_2^2\ge L^2K^h/E_2(A)$.
Before inserting this improved lower bound, the proof of
Theorem~\ref{thm:restricted17} gives both expansion ratios
on a set of size $\gg\lambda^2|X'_d|\gtrsim nK^{-2-g}$
at most a constant times
\[
 \frac{E_2(A)}
 {\lambda^8 |X'_d|^2 M_d^2\|\mu*\mu\|_2^2}
 \ll \frac{n^6K^{-2-h}}{(\lambda^2 |X'_d|)^2(\lambda^2 M_d)^4}
 \lesssim K^{2+16b+6g-h}.
\]
Reflect the output into $A$. If $h\ge16b+7g-1$ this suffices.

Otherwise condition a uniform additive quadruple $x+x'=y+y'$
on $W(x-y)\ge L$, an event of probability $K^{-h}$.
Except with conditional probability at most $1/100$,
the other difference $x-y'$ has multiplicity at least
$nK^{-1-h}/100$, by the first moment and the squared
multiplicity law. The same statement holds for the sum
$x+x'$. Let $D_0$ and $S_0$ be the two sets of such popular
differences and sums, both of size at most $100nK^{1+h}$.
Conditioning further on a suitable $w=x-y$ gives
$F=A\cap(w+A)$ of size at least $L$ on which at least
$49/50$ of the ordered pairs $(x,y')$ satisfy
$x-y'\in D_0$ and $x+y'-w\in S_0$.
Keep the elements with at most $|F|/4$ exceptional partners.
The resulting $U$ has size $\gg |F|$, and every element of
$U+U-w$ has at least $|F|/2$ representations in $D_0+S_0$
using common partners. Its expansion ratio is
\[
 \ll |D_0||S_0|/|F|^2
 \lesssim K^{2+2h+8b+2g}\le K^{40b+16g}\le K^{3-g}.
\]
Here $4b+g\le 2+g$, so the size requirement is preserved
in both cases. Apply Proposition~\ref{prop:capenergycompression} and take
roots. The argument allows the case, the difference and $h$
to vary with the power, since the final bounds are uniform.
\end{proof}

\subsection{A bound involving the small difference counts}
The two signs are interchangeable in choosing the starting
layer, since reflection leaves the autocorrelation unchanged.
Let $A$ be as in \eqref{eq:entropy17} with $K>1$. Put
$b=\min(b_+,b_-)$, $W(d)=r_{A-A}(d)$, and for $0<p<1$ write
\[
 v_p=\frac{1}{p\log K}\log\left(
 n^{p-2}\sum_d W(d)^{1-p}\right).
\]
This is a moment of the reciprocal multiplicity of the
difference of two independent uniform points. In particular
$v_p\ge1$ by convexity of $t^{-p}$, since the expected
multiplicity is $n/K$.

\begin{proposition}\label{prop:inverse}
With the notation above, if $g>0$ and
\[
 5v_p+12b+\left(\frac{43}{3}+\frac5p\right)g<11,
\]
then $n^{\theta_q}\le K^{(3-g)(1-\theta_q)+(11/5)\theta_q}$.
\end{proposition}
This criterion has no upper-tail hypothesis on either sign.

\begin{proof}
Take high Cartesian powers. The parameters $p,g,b,v_p$
are unchanged, and $n,K$ are raised to the same power.
In the remainder of the proof $n,K$ refer to the powered set,
and $\lesssim$ allows factors $K^{o(1)}$. By the weak law
as in \eqref{eq:entropy17}, for the chosen sign $\tau=\pm1$ there is a
layer $S$ of multiplicities $nK^{-1+b+o(1)}$ carrying at
least half the energy. Hence
\[
 |S|=nK^{1-2b+o(1)},\qquad
 D:=n^{-1}\sum_{i\in A}|B_i|=nK^{-b+o(1)},
 \qquad B_i=\{x\in A:x+\tau i\in S\}.
\]
Write $M_d=r_{S-S}(d)$, $N_d=W(d)$ and
$R(d)=M_d+K^{2-4b}N_d$. Then $\sum R\lesssim n^2K^{2-4b}$.
Consider the cost
\[
 C=\sum_{i\in A}\sum_{x,y\in B_i}\frac1{R(x-y)}.
\]

If $C\le n^2K^{-g}$, discard incidences $(i,x)$ for which
$x$ has fewer than $D/4$ partners in $A$, or
$\sum_{y\in B_i}1/R(x-y)>4nK^{-g}/D$. Some row has at least
$D/2$ surviving entries. On this set $Z$, of size $s$,
minimize $J=\|\mu*\mu\|_2^2$ subject to $\mu$ a probability
law and $\|\mu\|_\infty\le 2/s$. The convolution of $\mu$ with
$\ind_{\tau A}$ has mass at least $D/4$ on $S$, so
$J\ge D^4/(256|S|^2 E_2(A))\gtrsim1/(nK)$.
As in Theorem~\ref{thm:restricted17}, every $x$ in the set $U$
of unsaturated entries satisfies
$\sum_y\mu(y)(\mu*\mu)(x+y)\ge J$. For $x,x'\in U$,
Cauchy--Schwarz therefore yields
\[
 J^2\le\frac{16 nK^{-g}}{s^2D}
 \big((\mu*\mu)^2*R\big)(x+x').
\]
The convolution on the right has total mass $J\sum R$.
Since $|U|\ge s/2$, the expansion ratio is
$\lesssim nK^{-g}(\sum R)/(s^3DJ)\lesssim K^{3-g}$.

Otherwise write $X_d=A\cap(d+A)$ and $Y_d=S\cap(d+S)$.
For nonempty factors let $\sigma_d$ be the proportion of
$(x,t)\in X_d\times Y_d$ for which $t-x\in\tau A$, and take
it to be zero otherwise. Then
\[
 C=\sum_{d:R(d)>0} \frac{\sigma_d N_d M_d}{R(d)}> n^2 K^{-g}.
\]
The summand is bounded by $N_d$, by $\sigma_dN_d$, and by
$\sigma_dM_d K^{-2+4b}$. Since $\sum N_d=n^2$ and
$\sum N_d^{1-p}=n^{2-p}K^{pv_p}$, there is a $d$ with
\[
 N:=N_d\gg_p nK^{-v_p-g/p},\qquad
 \sigma:=\sigma_d\gg K^{-g},\qquad
 \sigma M_d\gg N K^{2-4b-g}.
\]
Indeed the total cost from the failure of any one of the
three bounds is at most one quarter of $n^2K^{-g}$ if the
respective constants are sufficiently small. For the first test use
$\sum_{0<N_d<T}N_d\le T^p\sum_d N_d^{1-p}$ with
$T=4^{-1/p}nK^{-v_p-g/p}$. For the other two tests bound each
failing summand by $N_d K^{-g}/4$.

Discard vertices of $Y_d$ of degree below $\sigma N/2$.
A dyadic class $Y$ of size $M$ remains with degrees between
$\lambda N$ and $2\lambda N$, $\lambda\gg\sigma$ and
$\lambda M\gtrsim \sigma M_d$. Put $Y_x=Y\cap(x+\tau A)$
for $x\in X_d$. If some $Y_x$ of size at least $nK^{-3/2}$
has energy $\ge |Y_x|^3K^{-1+g/3}$, apply
Theorem~\ref{thm:simultaneous} to a translated or reflected
copy inside $A$. This gives the desired expansion on a set
of size $\gg nK^{-2}$.
Otherwise average over uniform $x\in X_d$. The degree bounds give
$f:=\E_x\ind_{Y_x}\ge\lambda\ind_Y$ and $\E_x|Y_x|\le2\lambda M$.
For nonnegative $f$, the functional $\|f*f\|_2^{1/2}$ is monotone by
the convolution formula. By Parseval it equals $\|\widehat f\|_4$
with the unnormalized Fourier transform and uniform measure on
the dual group. Thus Minkowski's inequality and concavity give
\[
 \lambda E_2(Y)^{1/4}
 \le\E_x E_2(Y_x)^{1/4}
 \le (nK^{-3/2})^{3/4}+K^{(-1+g/3)/4}(2\lambda M)^{3/4}
 \lesssim K^{(-1+g/3)/4}(\lambda M)^{3/4}.
\]
Indeed $v_p\ge1$ implies $b<1/2$. The parameter hypothesis
and the lower bounds on $N$ and $\lambda M$ give
\[
 \lambda M\gtrsim nK^{-1/5-(8/5)b+(28/15)g}
 \ge nK^{-1}.
\]
Thus the small-neighborhood term is absorbed.
Apply Theorem~\ref{thm:restricted17} to $-X_d,Y,\tau A$.
The reflected output in $A$ has size
$\gg\lambda^2N\gtrsim nK^{-v_p-(2+1/p)g}\ge nK^{-11/5}$, and the second term
of the minimum gives expansion ratio at most
\[
 \lesssim
 \frac{K^{-2+g/3} n^5}{\lambda^{10} N^2(\lambda M)^3}
 \lesssim K^{5v_p+12b-8+(40/3+5/p)g}
 \le K^{3-g}.
\]
Apply Proposition~\ref{prop:capenergycompression} and
take roots to conclude.
\end{proof}

\section{Necessary conditions for equality in the leading rate}
Along any sequence of progression-free sets with $q,r\to\infty$,
$n\ge q^{r-O(1)}$ and $\log K/r\to\kappa_0/3$, the estimates above
force all of
\begin{equation}\label{eq:window18}
 b\ge3/40-o(1),\qquad
 b_++2b_-\le1/2+o(1),\qquad
 5v_p+12b\ge 11-o(1)
\end{equation}
for each fixed $p\in(0,1)$. Indeed, if any inequality fails by
a fixed margin on a subsequence, take a fixed positive saving
on that subsequence, using $\theta\to0$ and
$\theta\log n/r\ge\kappa_0-o(1)$. Thus $b\le1/6+o(1)$ as well.
For $b\le0.019325$, \eqref{eq:tworow18} allows $g=0.131$.
This recovers the asymptotic energy exponent
$\kappa_0/2.869$ without a tail test in that range.
In particular the earlier hypothesis $H_{+,0.002}\le K^{-0.01}$
implies $b\le0.002+K^{-0.01}$ by splitting the logarithmic mean
at the defining threshold.

For an explicit separation of the hypotheses, take
$P=\{(t,t^2):t\in\F_{17}\}$. Every sum determines its unordered
pair of summands, by recovering the two elementary symmetric
functions. Thus $P$ is progression-free, $K=289/33$, and
\[
 b_+=\frac{\log(34/33)-(\log 2)/33}{\log(289/33)}
      =0.0040778\ldots .
\]
Consequently \eqref{eq:tworow18} applies with $g=0.131$ to
every $P^j$, whereas $H_{+,0.002}(P^j)\to1$ by the weak law.
This illustrates only a difference in the hypotheses. The
powers here do not meet the large-field density requirement.
Separately, if $q,r\to\infty$, $n\ge q^{r-O(1)}$ and $b=o(1)$,
then choosing $g=(3-40b)/17$ gives
$\log K/r\ge17\kappa_0/48-o(1)$.

The three necessary inequalities in \eqref{eq:window18} are
compatible, even simultaneously for all $p$. Here is a family
showing this without the density requirement. For any prime
$q>38$ let
\[
 C=\{0,1,5,6,8,13,14,17,19\}\subseteq\F_q .
\]
Counting pairs gives $E_2(C)=257$,
$b_+(C)=0.119030\ldots$, $b_-(C)=0.183091\ldots$, and
$r_{C+C}(2x)=1$ for every $x\in C$.
For $j\ge1$ put $m=9^j$ and choose $3m$ distinct elements $t$
of $\F_{q^j}$. View this field as an additive vector space
over $\F_q$. In separate blocks take
\[
 A_j=\{(0,x,0,0):x\in C^j\}\ \cup\
     \{(1,0,t,t^2):t\text{ chosen}\}.
\]
The first coordinate separates two progression-free sets.
All nonzero differences within the second block are unique,
as are all differences between the blocks. The zero difference
has multiplicity $4m$ instead of $m$ for the first block alone.
Writing $K(A_j)=|A_j|^3/E_2(A_j)$ gives
\[
 E_2(A_j)=257^j+30m^2-3m,\qquad
 \log K(A_j)=j\log(729/257)+O(1).
\]
In either squared-count law the second block and the cross
pairs change the distribution by $O(m^2/257^j)$ in total
variation, and the normalized logarithms stay bounded.
On the original block changing the normalizations changes
the logarithms to base $K(A_j)$ by $O(1/j)$ uniformly, except
at zero difference, whose weight tends to zero. Thus the
two means tend to those of $C$. On the other hand a fraction
$(15m^2-3m)/(16m^2)$ of all ordered pairs already have a
unique difference from the second block or between blocks.
Jensen's inequality applied to the exponential gives, uniformly
for $0<p<1$,
\[
 v_p(A_j)\ge
 \frac{15m^2-3m}{16m^2}\frac{\log(4m)}{\log K(A_j)}
 \longrightarrow \frac{15\log9}{16\log(729/257)}>1.97
\]
where the limit refers to the lower bound.
Thus all three inequalities hold with strict margins for
large $j$. This example does not attain the dense energy
bound. In particular, passing to the first block alone removes
the abundant unique differences at a cost of a factor four in
cardinality. In a putative dense extremal sequence, the
necessary inequalities apply afresh to every subset retaining
the density and the limiting energy exponent.

\paragraph{A remaining incidence problem.}
The following observation isolates one possible way to strengthen
the second case in Theorem~\ref{thm:two18}.
Use the notation of Theorem~\ref{thm:restricted17}, and set
$B_x=Y\cap(A-x)$, $T(x,z)=|B_x\cap B_z|$,
$F=\ind_A*\ind_X*\ind_{-Y}$. Set
$H(x,z)=\sum_{y\in B_x\cap B_z}
 (\ind_X*\ind_{B_x})(z+y)^{-1}$.
Then
\[
 T(x,z)^2\le F(x+z)H(x,z),\qquad
 \sum_{x,z\in X} H(x,z)\le nN.
\]
Indeed a decomposition $z+y=u+v$ with $u\in X$, $v\in B_x$
gives $x+z=(x+v)+u-y$ with $x+v\in A$. The representations
are distinct for distinct $(y,u,v)$. Apply Cauchy--Schwarz.
Then for fixed $x$ and fixed $z+y\in A$, denominator
multiplicity dominates the number of terms.

Consequently if $U\subseteq X$ has size $\ge\eta N$ and for
all $x,z\in U$ we have
$T(x,z)\ge\eta\delta^2M$ and $H(x,z)\le n/(\eta N)$, then
\[
 \frac{|U+U|}{|U|}
 \le \frac{n^2}{\eta^4\delta^4NM}.
\]
This follows by summing $F$ over distinct outputs.
The selection of $d$ in the second case of the proof of
Theorem~\ref{thm:two18}, before truncation, works also for
$3/40<b\le1/6$. With
$X=-X'_d$, $Y=Y_d$, $\delta=\lambda$, target $\sigma A$,
such a subset with $\eta\ge K^{-u}$ would give ratio at most
$K^{2+4b+2g+4u+o(1)}$ after reflection. In particular the
central range $b\le 1/6$ would allow any $g,u\ge0$ with
$3g+4u<1/3$ if such subsets were available.
The average bound on $H$ alone does not justify the required
simultaneous pairwise bounds. We leave this step open.

\section{Questions and verification}\label{sec:verification}

Does there exist an absolute $\gamma>0$ for which the power $3$
in Theorem~\ref{thm:simultaneous} can be replaced by $3-\gamma$,
with a constant allowed to depend on $\varepsilon$? Even if we
allow $|U|\gg |A|K^{-C}$ for a fixed $C$, an improvement for
the sumset alone would increase the exponent in \eqref{eq:decay}.
The estimates above give neither a general saving of this kind
nor an example showing that $3$ is necessary.

The associated Lean~4 project proves Theorem~\ref{thm:simultaneous}
as \texttt{CubicBSG.cubic\_bsg\_card}, with the premise stated
using the cardinality of the set of ordered quadruples in $A^4$.
It also proves Lemma~\ref{lem:weightedtest} as
\texttt{CubicBSG.weighted\_extraction}. The finite sums in the
project use counting measure. The integrals over thresholds in
the text are implemented by finite sums over successive distinct
levels. The project uses Lean and mathlib v4.19.0. The remaining
results have mathematical proofs in the text and are outside the
scope of this formalization. The supplementary scripts check
small cases, examples and numerical estimates.

\paragraph{Use of generative AI.}
OpenAI ChatGPT and Codex contributed substantially to developing
the arguments, identifying and checking related results, searching
for counterexamples, preparing the English text and writing and
testing the Lean and Python code. The formal verification covers
only the statements identified above.

\end{document}